\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{listings}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\title{Exact Generalized Pigeonhole Principle,\\ Erd\H{o}s--Szekeres Monotone Subsequence Theorem,\\ and Sharp Witnesses}
\author{Jaden Wong}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external imports) of five foundational results connecting finite counting principles, set-theoretic equipotence, and extremal sequence combinatorics. First, by explicitly defining fiber cardinalities via prefix summation over $\operatorname{Fin} n$, we prove the exact fiber-sum identity $\sum_{y \in \operatorname{Fin} k} |f^{-1}(y)| = n$, the Dirichlet average-fiber principle asserting that some fiber has size at least $\lceil n / k \rceil$ (and strictly exceeding $q$ whenever $kq < n$), the generalized pigeonhole principle extracting a strictly increasing index map $g : \operatorname{Fin}(q+1) \to \operatorname{Fin} n$ landing in a single fiber, and the classical injectivity bound $n \le k$. Second, we formalize the Cantor--Schr\"oder--Bernstein theorem for arbitrary universe-polymorphic types via an inductive orbit-closure predicate $\mathrm{Reachable}(f,g)$, yielding an equivalence $A \simeq B$ from any pair of embeddings $A \hookrightarrow B$ and $B \hookrightarrow A$. Third, we give a complete formalization of Seidenberg's (1959) pigeonhole proof of the Erd\H{o}s--Szekeres monotone subsequence theorem in both a general two-relation form and the classical weak/strict forms over any strict linear order. Fourth, we construct the explicit block-reversal witness $w_{r,s}(t) = (s - 1 - \lfloor t/r \rfloor)r + (t \bmod r)$ on $\operatorname{Fin}(rs)$ and prove that it is injective and avoids both non-decreasing (hence strictly increasing) subsequences of length $r+1$ and strictly decreasing subsequences of length $s+1$. Fifth, we deduce the classical $n^2 + 1$ versus $n^2$ corollary and its exact sharpness. All theorems are machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}); the standalone Lean~4 package is supplied in \texttt{anc/}.
\end{abstract}

\section{Introduction}

Few principles in mathematics match the conceptual economy and breadth of application of the pigeonhole principle and its infinitary counterpart, the Cantor--Schr\"oder--Bernstein theorem. In finite combinatorics, the pigeonhole principle provides the shortest known proof of the Erd\H{o}s--Szekeres monotone subsequence theorem \cite{erdos1935}, due to Seidenberg \cite{seidenberg1959}. In set theory and type theory, the Cantor--Schr\"oder--Bernstein theorem \cite{bernstein1898} establishes that mutual embeddability implies equipotence, playing the role of antisymmetry for cardinality.

This paper documents a completely self-contained Lean~4.37.1 formalization (\texttt{HexagonPapers.Paper49}) of this entire cluster of results from first principles, without Mathlib or any external library dependencies. Our design emphasizes:
\begin{enumerate}
  \item \textbf{Minimal foundations.} Every helper---prefix sums, fiber counting, strict linear orders, embeddings, equivalences, and maximum-prefix dynamic programming---is written directly against Lean~4's core library.
  \item \textbf{Constructive extraction where possible.} The generalized pigeonhole principle not only asserts that some fiber exceeds $q$ in size, but also produces a strictly increasing index map $g : \operatorname{Fin}(q+1) \to \operatorname{Fin} n$ all of whose outputs hit that fiber. Likewise, the Erd\H{o}s--Szekeres theorem extracts an explicit strictly increasing index map realizing the monotone subsequence.
  \item \textbf{Universe polymorphism.} The Cantor--Schr\"oder--Bernstein theorem applies to arbitrary types $A : \operatorname{Type} u$ and $B : \operatorname{Type} v$, using a two-constructor inductive predicate for the orbit closure of $A \setminus g(B)$ under $g \circ f$.
  \item \textbf{Exact sharpness for all parameters.} The witness $w_{r,s}$ on $\operatorname{Fin}(rs)$ is proved sharp for all $r, s \in \mathbb{N}$, including degenerate zero cases.
\end{enumerate}

\section{Generalized Pigeonhole Principle and Dirichlet Form}

For a function $g : \mathbb{N} \to \mathbb{N}$ and $n \in \mathbb{N}$, we define the prefix sum $\operatorname{sumUpTo}(g, n) = \sum_{i=0}^{n-1} g(i)$ recursively. For a finite map $f : \operatorname{Fin} n \to \operatorname{Fin} k$ and $y \in \mathbb{N}$, the prefix fiber count $\operatorname{countPrefix}(f, y, m)$ counts indices $i < m$ with $f(i) = y$, and the fiber size is
\[
  \operatorname{fiberCount}(f, y) = \operatorname{countPrefix}(f, y, n).
\]

\begin{lemma}[Fiber-Sum Identity; \texttt{sum\_fiberCount}]
For every $f : \operatorname{Fin} n \to \operatorname{Fin} k$,
\[
  \sum_{y=0}^{k-1} \operatorname{countPrefix}(f, y, n) = n.
\]
\end{lemma}

\begin{proof}
By induction on $m \le n$, adding index $m$ adds the indicator $\mathbf{1}_{f(m)=y}$ to each fiber count. By additivity of $\operatorname{sumUpTo}$ and the fact that the indicator sums to $1$ over $\operatorname{Fin} k$, the total increases by $1$ at each step. Setting $m = n$ yields the identity.
\end{proof}

\begin{theorem}[Dirichlet Average-Fiber Principle; \texttt{exists\_fiberCount\_gt}, \texttt{dirichlet\_average\_fiber}]
Let $f : \operatorname{Fin} n \to \operatorname{Fin} k$.
\begin{enumerate}
  \item If $kq < n$, then there exists $y \in \operatorname{Fin} k$ such that $q < \operatorname{fiberCount}(f, y)$.
  \item If $k > 0$, then there exists $y \in \operatorname{Fin} k$ such that
  \[
    \left\lfloor \frac{n + k - 1}{k} \right\rfloor \le \operatorname{fiberCount}(f, y).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), if every fiber satisfied $\operatorname{fiberCount}(f, y) \le q$, then summing over $y \in \operatorname{Fin} k$ would give $n \le kq$, contradicting $kq < n$. For (2), the case $n = 0$ is trivial since $\lfloor (k-1)/k \rfloor = 0$. If $n > 0$, write $\lfloor (n+k-1)/k \rfloor = \lfloor (n-1)/k \rfloor + 1$ and observe $k \lfloor (n-1)/k \rfloor \le n - 1 < n$; applying (1) yields the required fiber.
\end{proof}

\begin{theorem}[Generalized Pigeonhole Principle; \texttt{generalized\_pigeonhole}]
If $kq < n$ and $f : \operatorname{Fin} n \to \operatorname{Fin} k$, then there exist $y \in \operatorname{Fin} k$ and a strictly increasing map $g : \operatorname{Fin}(q+1) \to \operatorname{Fin} n$ such that $f(g(i)) = y$ for all $i \in \operatorname{Fin}(q+1)$.
\end{theorem}

\begin{proof}
By \texttt{exists\_fiberCount\_gt}, pick $y \in \operatorname{Fin} k$ with $q + 1 \le \operatorname{fiberCount}(f, y)$. By induction on $m \le n$ (\texttt{exists\_fiber\_injective\_prefix}), there exists a strictly increasing map from $\operatorname{Fin}(\operatorname{countPrefix}(f, y, m))$ into $\{i < m : f(i) = y\}$. Setting $m = n$ and restricting to the first $q+1$ indices gives $g$.
\end{proof}

Specializing to $q = 1$ yields the classical pigeonhole principle (\texttt{pigeonhole\_fin}): if $k < n$, no map $f : \operatorname{Fin} n \to \operatorname{Fin} k$ is injective. By contraposition (\texttt{card\_inj\_le}), any injective map $f : \operatorname{Fin} n \to \operatorname{Fin} k$ forces $n \le k$.

\section{Cantor--Schr\"oder--Bernstein Theorem for Arbitrary Types}

Let $A : \operatorname{Type} u$ and $B : \operatorname{Type} v$. An \emph{embedding} $\operatorname{Embedding}(A, B)$ is a function $f : A \to B$ paired with a proof of injectivity; an \emph{equivalence} $\operatorname{Equiv}(A, B)$ consists of mutually inverse maps $A \to B$ and $B \to A$. Given any functions $f : A \to B$ and $g : B \to A$, define the inductive orbit-closure predicate $\operatorname{Reachable}_{f,g} : A \to \operatorname{Prop}$ with two constructors:
\begin{itemize}
  \item \texttt{base}: if $\forall b \in B,\, g(b) \neq a$, then $\operatorname{Reachable}_{f,g}(a)$;
  \item \texttt{step}: if $\operatorname{Reachable}_{f,g}(a)$, then $\operatorname{Reachable}_{f,g}(g(f(a)))$.
\end{itemize}
This is the least subset of $A$ containing $A \setminus g(B)$ and closed under $g \circ f$. Using classical choice, define $h : A \to B$ (\texttt{csbFun}) by
\[
  h(a) = \begin{cases}
    f(a) & \text{if } \operatorname{Reachable}_{f,g}(a), \\
    b_a & \text{otherwise, where } g(b_a) = a.
  \end{cases}
\]
Note that whenever $\neg \operatorname{Reachable}_{f,g}(a)$, the constructor \texttt{base} rules out $\forall b,\, g(b) \neq a$, so an element $b_a \in B$ with $g(b_a) = a$ exists.

\begin{theorem}[Cantor--Schr\"oder--Bernstein; \texttt{cantor\_schroder\_bernstein}]
For any types $A : \operatorname{Type} u$ and $B : \operatorname{Type} v$, if there exist embeddings $f : \operatorname{Embedding}(A, B)$ and $g : \operatorname{Embedding}(B, A)$, then $\operatorname{Nonempty}(\operatorname{Equiv}(A, B))$.
\end{theorem}

\begin{proof}
We verify that $h = \operatorname{csbFun}(f, g)$ is bijective, and then construct its inverse via \texttt{equivOfBijective}.

\emph{Injectivity} (\texttt{csbFun\_injective}). Suppose $h(a_1) = h(a_2)$.
\begin{itemize}
  \item If both $a_1, a_2$ are reachable, then $f(a_1) = f(a_2)$, so $a_1 = a_2$ by injectivity of $f$.
  \item If neither is reachable, then $a_1 = g(h(a_1)) = g(h(a_2)) = a_2$.
  \item If $a_1$ is reachable and $a_2$ is not, then $a_2 = g(h(a_2)) = g(h(a_1)) = g(f(a_1))$, which is reachable by \texttt{step}, a contradiction. The symmetric case is identical.
\end{itemize}

\emph{Surjectivity} (\texttt{csbFun\_surjective}). Given $b \in B$, consider $g(b) \in A$.
\begin{itemize}
  \item If $g(b)$ is not reachable, then $g(h(g(b))) = g(b)$, so $h(g(b)) = b$ by injectivity of $g$.
  \item If $g(b)$ is reachable, it cannot arise from \texttt{base} (since $g(b) = g(b)$), so it arises from \texttt{step}: there exists a reachable $a \in A$ with $g(f(a)) = g(b)$. By injectivity of $g$, $h(a) = f(a) = b$. \qedhere
\end{itemize}
\end{proof}

An immediate wrapper (\texttt{cantor\_schroder\_bernstein\_of\_exists}) states the result directly in terms of the existence of injective functions $f : A \to B$ and $g : B \to A$.

\section{Erd\H{o}s--Szekeres Monotone Subsequence Theorem}

Let $\operatorname{StrictLinearOrder}(\alpha)$ be a strict total order $(\alpha, <)$ (irreflexive, transitive, trichotomous), with induced weak order $a \le b \iff a < b \lor a = b$. For a binary relation $R$ on $\alpha$ and a sequence $f : \operatorname{Fin} n \to \alpha$, we say $f$ has an $R$-subsequence of length $k$ (\texttt{HasRelSubseq}) if there exists a strictly increasing index map $\mathrm{idx} : \operatorname{Fin} k \to \operatorname{Fin} n$ such that $R(f(\mathrm{idx}(i)), f(\mathrm{idx}(j)))$ for all $i < j$.

For any transitive relation $R$, define the maximum length of an $R$-chain ending at index $i$ by well-founded recursion on $i$:
\[
  \operatorname{bestChainLen}_R(f, i) = 1 + \max\bigl(\{0\} \cup \{\operatorname{bestChainLen}_R(f, j) : j < i \text{ and } R(f(j), f(i))\}\bigr).
\]
In the Lean formalization, the maximum is implemented via a simple recursive helper \texttt{maxPrefix} that makes the termination proof immediate. Three elementary properties hold:
\begin{enumerate}
  \item $\operatorname{bestChainLen}_R(f, i) \ge 1$ for every $i < n$ (\texttt{bestChainLen\_pos}).
  \item If $i < j < n$ and $R(f(i), f(j))$, then $\operatorname{bestChainLen}_R(f, i) < \operatorname{bestChainLen}_R(f, j)$ (\texttt{bestChainLen\_lt\_of\_rel}).
  \item For every $i < n$, there exists an $R$-chain of length $\operatorname{bestChainLen}_R(f, i)$ ending at or before $i$ (\texttt{exists\_rel\_chain\_ending\_at}).
\end{enumerate}

\begin{theorem}[General Seidenberg--Erd\H{o}s--Szekeres; \texttt{erdos\_szekeres\_general}]
Let $R_1, R_2$ be transitive binary relations on $\alpha$ such that $R_1(a, b) \lor R_2(a, b)$ holds for all $a, b \in \alpha$. For any $n, r, s \in \mathbb{N}$ with $rs < n$ and any sequence $f : \operatorname{Fin} n \to \alpha$, either $f$ contains an $R_1$-subsequence of length $r+1$ or an $R_2$-subsequence of length $s+1$.
\end{theorem}

\begin{proof}
If some $i \in \operatorname{Fin} n$ satisfies $\operatorname{bestChainLen}_{R_1}(f, i) \ge r+1$, then truncating the chain from \texttt{exists\_rel\_chain\_ending\_at} produces an $R_1$-subsequence of length $r+1$. Similarly, if some $i$ satisfies $\operatorname{bestChainLen}_{R_2}(f, i) \ge s+1$, we obtain an $R_2$-subsequence of length $s+1$.

Otherwise, every $i \in \operatorname{Fin} n$ satisfies $1 \le \operatorname{bestChainLen}_{R_1}(f, i) \le r$ and $1 \le \operatorname{bestChainLen}_{R_2}(f, i) \le s$. Define $\varphi : \operatorname{Fin} n \to \operatorname{Fin}(rs)$ by encoding the pair
\[
  \bigl(\operatorname{bestChainLen}_{R_1}(f, i) - 1,\; \operatorname{bestChainLen}_{R_2}(f, i) - 1\bigr)
\]
as $a \cdot s + b$. Since $rs < n$, the classical pigeonhole principle (\texttt{pigeonhole\_fin}) yields distinct indices $i \neq j$ with $\varphi(i) = \varphi(j)$. Recovering quotient and remainder modulo $s$ forces both chain lengths to agree at $i$ and $j$. Assume without loss of generality that $i < j$. By totality, either $R_1(f(i), f(j))$ or $R_2(f(i), f(j))$; in either case \texttt{bestChainLen\_lt\_of\_rel} produces a strict inequality between equal natural numbers, a contradiction.
\end{proof}

Applying this to $(R_1, R_2) = (\le, >)$ yields the weak/strict Erd\H{o}s--Szekeres theorem (\texttt{erdos\_szekeres}): every sequence of length $> rs$ in a strict linear order has a non-decreasing subsequence of length $r+1$ or a strictly decreasing subsequence of length $s+1$. When $f$ is injective (\texttt{erdos\_szekeres\_strict}), equality cannot occur between distinct indices, upgrading non-decreasing to strictly increasing.

\section{Exact Sharpness Witnesses and the $n^2 + 1$ vs.\ $n^2$ Corollary}

For all $r, s \in \mathbb{N}$, define the block-reversal sequence $w_{r,s} : \operatorname{Fin}(rs) \to \mathbb{N}$ (\texttt{esWitness}) by
\[
  w_{r,s}(t) = \bigl(s - 1 - \lfloor t / r \rfloor\bigr) r + (t \bmod r).
\]
Equivalently, $w_{r,s}$ concatenates $s$ blocks of length $r$, each internally strictly increasing, with block heights strictly decreasing from left to right.

\begin{example}
For $r = 3$ and $s = 2$, $w_{3,2} = (3, 4, 5, 0, 1, 2)$ has length $6 = 3 \cdot 2$. Its longest increasing subsequence has length $3$ (e.g., $3, 4, 5$) and its longest decreasing subsequence has length $2$ (e.g., $3, 0$).
\end{example}

\begin{theorem}[Exact Sharpness; \texttt{erdos\_szekeres\_sharp}]
For all $r, s \in \mathbb{N}$, the sequence $w_{r,s} : \operatorname{Fin}(rs) \to \mathbb{N}$ is injective and contains:
\begin{enumerate}
  \item no non-decreasing subsequence of length $r + 1$ (\texttt{esWitness\_no\_nondec}),
  \item hence no strictly increasing subsequence of length $r + 1$ (\texttt{esWitness\_no\_strict\_inc}), and
  \item no strictly decreasing subsequence of length $s + 1$ (\texttt{esWitness\_no\_strict\_dec}).
\end{enumerate}
\end{theorem}

\begin{proof}
If $r = 0$ or $s = 0$, the domain $\operatorname{Fin}(rs) = \operatorname{Fin} 0$ is empty and all claims hold vacuously. Assume $r, s > 0$.

\emph{Injectivity.} The remainder and quotient of $w_{r,s}(t)$ upon division by $r$ recover $t \bmod r$ and $s - 1 - \lfloor t/r \rfloor$ uniquely; since $\lfloor t/r \rfloor < s$, this recovers $\lfloor t/r \rfloor$ and hence $t$.

\emph{No non-decreasing subsequence of length $r+1$.} Suppose $\mathrm{idx} : \operatorname{Fin}(r+1) \to \operatorname{Fin}(rs)$ is a non-decreasing subsequence. If two indices $i < j$ lay in different blocks $\lfloor \mathrm{idx}(i)/r \rfloor < \lfloor \mathrm{idx}(j)/r \rfloor$, then
\[
  w_{r,s}(\mathrm{idx}(j)) < (s - 1 - \lfloor \mathrm{idx}(j)/r \rfloor + 1)r \le (s - 1 - \lfloor \mathrm{idx}(i)/r \rfloor)r \le w_{r,s}(\mathrm{idx}(i)),
\]
contradicting $w_{r,s}(\mathrm{idx}(i)) \le w_{r,s}(\mathrm{idx}(j))$. Hence all $r+1$ indices lie in a single block, so $i \mapsto \mathrm{idx}(i) \bmod r$ is an injective map $\operatorname{Fin}(r+1) \to \operatorname{Fin} r$, contradicting \texttt{card\_inj\_le}.

\emph{No strictly decreasing subsequence of length $s+1$.} If two indices $i < j$ of a strictly decreasing subsequence lay in the same block, then $\mathrm{idx}(i) \bmod r < \mathrm{idx}(j) \bmod r$, forcing $w_{r,s}(\mathrm{idx}(i)) < w_{r,s}(\mathrm{idx}(j))$, a contradiction. Thus $i \mapsto \lfloor \mathrm{idx}(i)/r \rfloor$ is an injective map $\operatorname{Fin}(s+1) \to \operatorname{Fin} s$, again contradicting \texttt{card\_inj\_le}.
\end{proof}

Setting $r = s = n$ yields the classical symmetric corollary:

\begin{corollary}[$n^2 + 1$ vs.\ $n^2$; \texttt{erdos\_szekeres\_square}, \texttt{erdos\_szekeres\_square\_strict}, \texttt{erdos\_szekeres\_square\_sharp}]
For every $n \in \mathbb{N}$:
\begin{enumerate}
  \item Every sequence of length $n^2 + 1$ in a strict linear order contains either a non-decreasing subsequence of length $n + 1$ or a strictly decreasing subsequence of length $n + 1$ (and strictly increasing or strictly decreasing if the sequence is injective).
  \item There exists an injective sequence of length $n^2$ in $\mathbb{N}$ containing neither a non-decreasing (hence strictly increasing) nor a strictly decreasing subsequence of length $n + 1$.
\end{enumerate}
\end{corollary}

\section{Formal Verification Summary}

The standalone Lean~4.37.1 package in \texttt{anc/} consists of \texttt{Paper49.lean}, \texttt{lean-toolchain}, \texttt{lakefile.toml}, and \texttt{LICENSE}. It builds with \texttt{lake build} with zero errors and zero warnings. Table~\ref{tab:theorems} summarizes the principal verified declarations. An automated check confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, custom \texttt{axiom}, \texttt{unsafe}, or \texttt{implemented\_by}, and \texttt{\#print axioms} confirms that every theorem in Table~\ref{tab:theorems} depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[h]
\centering
\small
\begin{tabular}{ll}
\toprule
Lean Declaration & Mathematical Statement \\
\midrule
\texttt{sum\_fiberCount} & $\sum_{y < k} |f^{-1}(y)| = n$ \\
\texttt{exists\_fiberCount\_gt} & $kq < n \implies \exists y,\, q < |f^{-1}(y)|$ \\
\texttt{dirichlet\_average\_fiber} & $k > 0 \implies \exists y,\, \lceil n/k \rceil \le |f^{-1}(y)|$ \\
\texttt{generalized\_pigeonhole} & $kq < n \implies$ strictly increasing $g : \operatorname{Fin}(q+1) \to f^{-1}(y)$ \\
\texttt{pigeonhole\_fin} & $k < n \implies \exists i \neq j,\, f(i) = f(j)$ \\
\texttt{card\_inj\_le} & $f : \operatorname{Fin} n \to \operatorname{Fin} k$ injective $\implies n \le k$ \\
\texttt{cantor\_schroder\_bernstein} & $(A \hookrightarrow B) \to (B \hookrightarrow A) \to \operatorname{Nonempty}(A \simeq B)$ \\
\texttt{erdos\_szekeres\_general} & General Seidenberg theorem for total transitive $R_1, R_2$ \\
\texttt{erdos\_szekeres} & Weak/strict Erd\H{o}s--Szekeres ($rs < n$) \\
\texttt{erdos\_szekeres\_strict} & Strict Erd\H{o}s--Szekeres for injective sequences \\
\texttt{erdos\_szekeres\_sharp} & Injective witness $w_{r,s}$ of length $rs$ \\
\texttt{erdos\_szekeres\_square} & $n^2 + 1$ monotone subsequence corollary \\
\texttt{erdos\_szekeres\_square\_sharp} & Exact sharpness witness of length $n^2$ \\
\bottomrule
\end{tabular}
\caption{Summary of verified theorems in \texttt{HexagonPapers.Paper49}.}
\label{tab:theorems}
\end{table}

\end{document}